\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[margin=30mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage{tikz}
\usepackage{xcolor}
\definecolor{ink}{RGB}{20,65,108}
\definecolor{accent}{RGB}{157,59,24}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Graph saturation numbers with no period of convergence},
pdfauthor={Dömötör Pálvölgyi},
pdfsubject={Extremal graph theory and finite spectra}]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newcommand{\sat}{\operatorname{sat}}
\newcommand{\F}{\mathcal F}
\newcommand{\N}{\mathcal N}
\newcommand{\D}{\mathcal D}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\arxivlink}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hx}[1]{\href{https://hexagonmath.org/#1}{hexagon:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\begin{document}
\thispagestyle{plain}
\vspace*{8mm}
\begin{center}
  {\LARGE Graph saturation numbers with no period of convergence\par}
  \vspace{1em}
  {\large D\"om\"ot\"or P\'alv\"olgyi\textsuperscript{*}\par}
  \vspace{.7em}
  27 December 2026
\end{center}
\begingroup
\renewcommand{\thefootnote}{\fnsymbol{footnote}}
\footnotetext[1]{ELTE E\"otv\"os Lor\'and University and Alfr\'ed R\'enyi
Institute of Mathematics, Budapest, Hungary.
Email: \href{mailto:domotor.palvolgyi@ttk.elte.hu}{\nolinkurl{domotor.palvolgyi@ttk.elte.hu}}.
Supported by the NRDI EXCELLENCE-24 grant no.~151504
\emph{Combinatorics and Geometry} and by the ERC Advanced Grant
no.~101054936 \emph{ERMiD}.}
\endgroup
\vspace{1.3em}
\begin{quotation}
\small
\begin{center}\textbf{Abstract}\end{center}
We construct a graph $H$ for which $\sat(n,H)/n$ fails to converge
on every infinite arithmetic progression. The ratio tends uniformly
to its global limit inferior on a sequence of intervals of consecutive
orders. On another sequence of intervals it exceeds this value by
a fixed positive constant. The lengths of both kinds of intervals
are proportional to their starting points. The construction encodes
finite rooted binary trees in cubic graphs and uses two independent
changes of coprime sizes to fill the low-density intervals.
The main theorem has been verified in Lean.
\end{quotation}
\markboth{Graph saturation numbers on arithmetic progressions}{Graph saturation numbers on arithmetic progressions}


\medskip
\noindent\textbf{Author's note.} D\"om\"ot\"or P\'alv\"olgyi posed the
residue-class question and its strengthening to every arithmetic
progression, motivated by Lu, Pan and Zhang~\cite{LPZ}.
ChatGPT (OpenAI) developed the counterexample and all new arguments
in this paper, checked and revised the proof, and produced the text,
figure, \LaTeX{} source, and Lean formalization.

\section{Introduction}

All graphs are finite, simple and undirected. Containment means ordinary
subgraph containment, so extra edges are allowed in every embedding.
A graph is $H$-saturated if it is $H$-free and adding any missing edge creates
a copy of $H$. Write $\sat(n,H)$ for the minimum number of edges of such a
graph on $n$ vertices. We assume that $H$ has an edge.

The classical result of Erd\H os, Hajnal and Moon~\cite{EHM} determines
$\sat(n,K_r)$. K\'aszonyi and Tuza~\cite{KT} proved the general linear upper
bound. Tuza~\cite{Tuza} conjectured that $\sat(n,H)/n$ always converges.
Truszczy\'nski and Tuza~\cite{TT} identified the regime below slope one,
for which Calbet and Freschi~\cite{CF} gave a corrected proof. For families
of forbidden graphs, examples of nonconvergence are due to
Pikhurko~\cite{Pik99,Pik}, Kostochka and Pikhurko~\cite{KP}, and
Chakraborti and Loh~\cite{CL}. Calbet and Freschi~\cite{CF} also described
the great flexibility possible for infinite families.

Lu, Pan and Zhang~\cite{LPZ} disproved Tuza's conjecture with a single
$111$-vertex graph. Their construction has a unique low-density form,
ten universal vertices joined to disjoint $28$-cliques. Its orders are
precisely $10\bmod 28$ for sufficiently large $n$. This suggests asking
whether passing to a suitable modulus always restores convergence.

\begin{thm}\label{main}
There are a graph $H$ with an edge and constants $c,\varepsilon,\delta>0$
with the following properties.
\begin{enumerate}
\item $\sat(n,H)\ge cn-O(1)$ for all sufficiently large $n$.
\item There are intervals $I_h$ and $J_h$ of consecutive integers,
  with starting points tending to infinity. Each interval has length
  at least $\delta$ times its starting point. Uniformly on the $I_h$
  we have $\sat(n,H)=cn+O(1)$. On the $J_h$ we have
  $\sat(n,H)>(c+\varepsilon)n$.
\end{enumerate}
In particular, on every infinite set of orders with bounded gaps the
ratio $\sat(n,H)/n$ has limit inferior $c$ and limit superior at least
$c+\varepsilon$.
\end{thm}

Taking the set to be any infinite arithmetic progression answers the
strengthened residue-class question. For comparison, eventual affine
recurrences have recently been obtained for cycles of every fixed length
at least eight~\cite{CW,Cao}.

We first describe a finite list of forbidden subgraphs whose allowable
cubic orders lie in separated groups. We then transfer those orders
to the saturation problem. At each vertex of the cubic graph we
attach two or three large cliques with just that vertex in common.
The edges between these common vertices retain the information about
the cubic graph. Varying the number of extra cliques in bounded
increments fills the intervals of low-density orders.

Two ideas from~\cite{LPZ} are essential here. Different deletions of a
fixed number of vertices from $H$ implement different forbidden
configurations, and equality in a local edge count forces a clique.
The latter idea goes back to the edge weight of Cameron and
Puleo~\cite{CP}. We use pairs far apart after deleting the vertices of high
degree. This lets paths of length three contribute to the count.
A second count will remove even boundedly many exceptions to the
structure, which matters when determining the exact possible orders.

\section{Cubic graphs with separated ranges of orders}\label{sec:cubic}

For a finite family $\F$ of nonempty graphs put
\[
 \N(\F)=\{v(B): B\text{ is a nonempty cubic graph containing no }F\in\F\}.
\]
Here $v(B)$ and $e(B)$ denote the numbers of vertices and edges.
Sparse spectra for bounded-degree relational structures are familiar
in finite model theory. In particular Dawar and Kopczy\'nski
\cite[Example 3.2]{DK} obtain the powers of two. We give the encoding
needed here, including the passage to ordinary subgraphs of unlabelled
cubic graphs.

\begin{lem}\label{sparse}
There are a finite family $\F$ and a sequence $(b_h)_{h\ge1}$ of
positive integers with
\[
 \N(\F)=\bigcup_{h\ge1}\{b_h+6j:0\le j\le 2^h-2\}.
\]
The sequence satisfies $b_h\ge20(2^h-1)$ and $b_{h+1}=2b_h+O(1)$.
\end{lem}
\begin{proof}
\emph{The labelled model.}
Consider a nonempty finite set with a successor permutation $\sigma$.
Each element is a root, a left child or a right child, and independently
terminal or internal. There is at most one root, and a root is fixed by
$\sigma$. Each nonroot has one parent, a root has none, and each
internal element $x$ has one left child $\ell(x)$ and one right child
$r(x)$. The parent and child incidences are reciprocal and respect the
marks. Terminal elements have no children. Terminal status is constant
on each cycle of $\sigma$. For every internal $x$ require
\[
 \sigma(\ell(x))=r(x),\qquad \sigma(r(x))=\ell(\sigma(x)).
\]

The children of a successor cycle of length $b$ form one cycle of
length $2b$. Indeed, they occur in left--right pairs in the cyclic
order of their parents, and all $2b$ children are distinct. Every
nonroot cycle is obtained this way by taking the parent of any of its
elements. Following parent cycles therefore halves the cycle length
until one reaches a root. There is exactly one root and one successor
cycle at each level, since each internal cycle has just one child
cycle. For any height $h\ge1$ an explicit model has elements $(i,j)$
with $0\le i<h$ and $0\le j<2^i$. At level $i$ the successor adds one
to $j$ modulo $2^i$, and the two children have indices $2j$ and
$2j+1$ at level $i+1$. The last level is terminal.

\emph{The cubic encoding.}
For each nonnegative integer $a$, form a marker $M_a$ by subdividing
one edge of the prism $C_{a+4}\square K_2$ and replacing each vertex
by a triangle. Assign the edges incident with an old vertex to
distinct vertices of its triangle. The edges between triangles
still lie on cycles, inherited from the subdivided prism. Thus
$M_a$ is connected and bridgeless. It has $6a+27$ vertices, one of
degree two and all others of degree three. Its degree-two vertex is used to attach it by a
single edge.

Replace each element by a $20$-cycle with ports at positions
$0,4,8,12,16$, for successor, predecessor, parent, left child and
right child, respectively. Join each successor port to the
predecessor port of its successor. Join each used child port to the
parent port of that child. A fixed point of $\sigma$ uses two
different ports of its own cycle. Attach a marker at every unused
port and every nonport. At position $1$ use $M_0$ for a root and $M_1$ otherwise.
At an unused port $j$ use $M_{2+j}$. At every other nonport $j$,
the default marker is $M_{30+6j+2\lambda+\tau}$, where
$\lambda=0,1,2$ for a root, left child or right child, respectively,
and $\tau=1$ for a terminal element and $0$ otherwise.
At position $19$ of each nonroot cycle, we may independently increase
the marker index by one. Write $B_h$ for the graph with all default
markers at height $h$.

\emph{From local tests to ordinary forbidden subgraphs.}
In any cubic graph, require each rooted radius-$R$ ball to occur
as a rooted ball in some graph from these collections, where the ball includes all edges
induced by its vertices. We use $R=1100$. The finite family of
ordinary subgraphs enforcing this test is particularly simple.
Take every induced radius-$(R+1)$ ball in a cubic graph whose root
fails the test and forget the root. There are finitely many
isomorphism types because the degree and radius are bounded.
If one of these balls embeds in another cubic graph, all three
neighbours of every source vertex within distance $R$ are already
present in the ball. Their images exhaust the neighbours of the
corresponding target vertex. Induction on distance therefore
identifies the radius-$R$ balls at the two roots, including the
edges on their boundaries. Thus the image of the root fails the
test. Conversely a failed test supplies a forbidden ball at that
root.

The ball test recovers the labelled model as follows. In each
encoded graph the vertices lying in triangles are precisely the marker
vertices. The remaining graph is made of the $20$-cycles and a
matching of links between ports, so contains no triangles.
The components on the triangle vertices are the markers. Each has
one attachment to the rest of the graph. The matching of links
consists exactly of the edges whose two ends have degree three
after the marker vertices are removed. Deleting these edges
recovers the $20$-cycles. A marker of type $0$ or $1$ singles out position $1$ of each cycle.
The choice at position $19$ does not affect this test or the
orientation of the cycle. Of its two neighbours on the cycle,
position $0$ has a port link and position $2$ carries a marker.
This orients the cycle and makes its positions intrinsic. The
positions of the used ports recover the root status, child side
and terminal status.

All these identifications and the checks of the parent and
successor rules take place inside the chosen radius. The markers
have at most $927$ vertices. Their vertices and exterior
neighbours can be inspected from the attachment, while walking
around a $20$-cycle takes at most $19$ steps. The rule involving
$\sigma(r(x))$ and $\ell(\sigma(x))$ inspects cycles at most two
port links away from the cycle of $x$. Three full cycle walks
and two links, together with a marker and its exterior neighbours,
fit within radius $1100$. A ball centred in a marker contains
the whole component and its attachment. Hence the ball test
gives the same intrinsic identifications at every vertex, and
the local rules hold in the recovered model.

Add to $\F$ the disjoint union of two copies of $M_0$ to enforce
at most one root. Every copy of $M_0$ lies in one marker component
because its vertices are in triangles and it is connected.
If its image were a proper subset of the component, at most
one edge of the component could leave the image, since only
one vertex of $M_0$ has degree below three. This contradicts
connectedness and bridgelessness. Thus each encoded graph avoids this last obstruction, and conversely every nonempty
$\F$-free cubic graph has exactly one root by the labelled
model argument.

\emph{Counting orders.}
Let $b_h=v(B_h)$. The $20$-cycles alone contribute $20(2^h-1)$
vertices. For $h\ge2$ let $u$ be the sum of the costs of a nonroot
internal left and right element, and $v$ the sum of the corresponding
terminal costs in $B_h$. Each cost includes the cycle and its markers.
If $w$ is the cost of the internal root, then
\[
 b_h=w+v+(u+v)(2^{h-2}-1).
\]
Indeed there are $2^{h-2}$ terminal elements of each side and
$2^{h-2}-1$ nonroot internal elements of each side. This gives
$b_{h+1}=2b_h+O(1)$. Exactly $2^h-2$ elements are nonroots, and each
may independently contribute six extra vertices. This proves the
formula for $\N(\F)$.
\end{proof}

\section{The transfer construction}

\begin{prop}\label{transfer}
For every finite family $\F$ of nonempty graphs there are positive
integers $s,L$, with $12\mid L$, a graph $H$ and positive constants
$c,\varepsilon$ with the following properties. Put $D=L-1$ and
$A=2L-1$.
\begin{enumerate}
\item For every sufficiently large $b\in\N(\F)$ and
  $0\le\ell\le b$ there is an $H$-saturated graph of order
  $n=s+Ab+D\ell$ with
  \begin{equation}\label{eq:join-count}
  e=c(n-s)+\binom{s}{2}+\frac{D(1-\alpha)}2\ell,
  \qquad \alpha=\frac{L+2}{2L-1}<1.
  \end{equation}
\item If an $H$-saturated graph of sufficiently large order $n$
  has at most $(c+\varepsilon)n$ edges, then it has the order and
  edge count in part~(1) for some such $b$ and $\ell$.
\end{enumerate}
\end{prop}

\subsection{Windmills and configurations}
A \emph{windmill} consists of two $L$-cliques, called petals, sharing
exactly one vertex, the centre. We call the other vertices leaves.
For any graph $B$, form $W(B)$ by making each vertex the centre of its
own windmill and keeping the edges of $B$. For $T\subseteq V(B)$,
write $W(B,T)$ for the graph obtained by attaching a third petal
at each centre in $T$. Put $J(B,T)=K_s\vee W(B,T)$, where $\vee$
denotes complete join. For cubic $B$ we have
\[
 v(W(B))=(2L-1)v(B),\qquad 2e(W(B))=(2L(L-1)+3)v(B).
\]
Set
\begin{equation}\label{parameters}
 m_0=L-1,\quad \alpha=\frac{L+2}{2L-1},\quad
 \beta=m_0+2s,\quad c=\frac{\beta+\alpha}{2},\quad
 \varepsilon=\frac1{2L}.
\end{equation}
Each third petal adds $D$ vertices and $LD/2$ edges to $W(B)$.
The join adds $s$ edges per vertex outside the core and $\binom{s}{2}$
edges inside the core. Since $L+2s-2c=1-\alpha$, the edge count is
\eqref{eq:join-count}.

Take $L$ divisible by four and put $t=L/4$. The following list
$\D$ specifies all vertices, identifications and edges of each graph.
Distinct windmills in a description are vertex-disjoint. We use $x$
for a leaf and $z$ for a centre in the descriptions involving both.

\begin{description}
\item[$D_0$] Two windmills with an edge $ab$ between leaves in different windmills.
\item[$D_1$] A clique $K_L$ with a new vertex adjacent to $t$ of its vertices.
\item[$D_2$] A $K_L$ and a $K_{L-t}$ sharing exactly two vertices.
\item[$D_3$] A $K_L$ with two disjoint $K_{L-1}$'s, each meeting it in one vertex, at different vertices.
\item[$D_4$] Four $K_L$'s sharing one common vertex and otherwise disjoint.
\item[$D_5$] A windmill with one edge joining leaves in different petals.
\item[$D_6$] $W(K_{1,3})$ and a further windmill, with an edge $xz$
from a leaf of the further windmill to the centre $z$ representing the
degree-three vertex of the star.
\item[$D_7$] $W(K_{1,3})$ with an edge $xz$ as above, now taking $x$
in the windmill of one of the three neighbours of $z$.
\item[$D_8$] $W(K_{1,4})$.
\item[$D_F$] $W(F)$, one for each $F\in\F$.
\end{description}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round]
\newcommand{\fanpic}[2]{%
\begin{scope}[shift={(#1,#2)}]
\draw[ink,fill=ink!8] (0,0)--(-.54,.34)--(-.54,-.34)--cycle;
\draw[ink,fill=ink!8] (0,0)--(.54,.34)--(.54,-.34)--cycle;
\fill[ink] (0,0) circle (1.7pt);
\end{scope}}
\foreach \offset in {0,6.6}{
\begin{scope}[shift={(\offset,0)}]
\draw[thick] (0,0)--(-1.6,1.05) (0,0)--(1.6,1.05) (0,0)--(0,-1.3);
\fanpic{0}{0}\fanpic{-1.6}{1.05}\fanpic{1.6}{1.05}\fanpic{0}{-1.3}
\node[above=1pt] at (0,0) {$z$};
\end{scope}}
\fanpic{-2.15}{-1.05}
\draw[accent,very thick](-1.61,-.71) .. controls (-.94,-.95) and (-.32,-.65) .. (0,0);
\fill[accent] (-1.61,-.71) circle (1.8pt) node[left=1pt,above] {$x$};
\draw[accent,very thick](5.54,.71) .. controls (5.66,.08) and (6.06,-.55) .. (6.6,0);
\fill[accent] (5.54,.71) circle (1.8pt) node[left] {$x$};
\node at (0,-2.05) {$D_6$};
\node at (6.6,-2.05) {$D_7$};
\end{tikzpicture}
\caption{Each shaded triangle represents a whole $K_L$. The extra
edge $xz$ is shown in red. The two configurations distinguish whether
the centre of the windmill of $x$ is already a neighbour of $z$.}
\label{fig:two}
\end{figure}

Call a vertex of a graph $Q$ \emph{covered} if it occurs in $Q$ as a leaf
of a windmill or as the central vertex $z$ of $W(K_{1,3})$. This is an
existential condition on copies, with no prescribed partition of $Q$.

\begin{lem}\label{wind}
If every vertex of $Q$ is covered and $Q$ avoids $\D$, then $Q=W(B,T)$
for an $\F$-free cubic graph $B$ and $T\subseteq V(B)$. Conversely, every such $W(B,T)$ avoids
$\D$ and has every vertex covered.
\end{lem}
\begin{proof}
If two distinct $L$-cliques meet in at least $t$ vertices, take
the first clique and a vertex of the second outside it to obtain
$D_1$. If the intersection has size $j$ with $2\le j<t$,
retain two common vertices and $L-t-2$ private vertices of the
second clique to obtain $D_2$. Thus distinct $L$-cliques meet in
at most one vertex. If an $L$-clique meets two others at different
vertices, trim each of the latter by one vertex to obtain $D_3$.
If the latter cliques have a common vertex, discard it from one
of them, keeping both attachment vertices. Also $D_4$ excludes
four $L$-cliques through a single vertex.

Thus the $L$-cliques group into disjoint collections of at most three,
each with a single common vertex when it has at least two cliques.
For any $L$-clique, take a vertex outside its common vertex, if it has
one. Coverage of this vertex requires two intersecting $L$-cliques
including the original clique. Therefore each collection has two or
three petals. Coverage also ensures that every vertex lies in such a
collection.

Any pair of petals containing a centre prevents it from being a leaf
in any windmill copy. Coverage at a centre therefore gives three
neighbours in the centre graph. The absence of $D_8$ bounds this
degree by three. The absence of $D_0,D_5$ excludes extra edges
between leaves. An extra leaf--centre edge gives $D_6$ or $D_7$
as in Figure~\ref{fig:two}, using the three neighbours of the
centre. At every centre we may choose any two petals, retaining any
petal that contains a specified leaf. Finally the absence of the $D_F$ makes the centre graph
$\F$-free.

Conversely, in $W(B,T)$ every clique of order at least five lies
in a petal, since the centre graph has maximum degree three.
A vertex outside a petal has at most one neighbour in it, which
excludes $D_1$. For $D_2,D_3,D_4$, the constituent cliques must
occupy distinct petals, and their intersections are incompatible
with those of the prescribed petals. Each copy of a windmill
uses two petals at one centre. Hence $D_0,D_5,D_6,D_7$ would
require an extra edge at a leaf. The degree bound on the centre
graph excludes $D_8$, and $\F$-freeness excludes each $D_F$.
Cubicity also supplies a covering copy at every centre.
\end{proof}
\subsection{Marking the configurations}\label{sec:mark}

Index the list other than $D_0$ as $D_i$, $1\le i\le g$, using indices
after $8$ for the $D_F$. If needed, append copies of $K_5$ to the
list of cubic obstructions so that $3$ divides $g$. No cubic graph
contains $K_5$, so these entries leave $\N(\F)$ unchanged. Fix
\[
 q=1000,\qquad
 p=100+\sum_{F\in\F}v(F),\qquad k=pq,\qquad s=gk.
\]
Take $L=4\cdot 10^6s$. Since $3\mid g$, this makes $12\mid L$. The list of configurations and all marking
parameters are fixed before $L$ is chosen. All constants in $O(1)$ below may depend on this fixed
construction.

For each $i$ we build $M_i$ from $D_i$ by adding disjoint windmills.
Mark $p$ pairwise disjoint sets of $q$ vertices in $M_i$, called
\emph{blocks}, with union $S_i$. Each block has a designated supporting
$L$-clique containing it. In a windmill, marking a centre means taking
the centre and $q-1$ leaves in a single petal. Marking a leaf means
taking $q$ leaves in its petal including that leaf.

\begin{itemize}
\item Number the vertices of the main $K_L$ in $D_1,D_2,D_3,D_4$
from $0$ to $L-1$. Use $0,\ldots,t-1$ as the neighbours of the new
vertex in $D_1$, $0,1$ as the intersection in $D_2$, $0,1$ as the
two attachment vertices in $D_3$, and $0$ as the common vertex in
$D_4$. In each case mark $0,2,3,\ldots,q$ in the main clique.
\item In $D_5$ mark both ends of the extra edge as leaves, in their
respective petals.
\item In $D_6,D_7$ mark $x$ as a leaf and mark the centres of all
windmills other than the one containing $x$. In particular $z$ is marked.
\item In $D_8$ and in each $D_F$ mark every centre.
\end{itemize}

Complete the list to $p$ blocks as follows. In one new windmill take
\emph{two} disjoint blocks of leaves in the same petal. For every other
block still needed use one block of leaves in its own new windmill.
There is room for the two special blocks by the choice of $p$.
The only coincident supporting cliques are those of this pair. All
distinct supporting cliques in the same group meet in at most one
vertex. In particular any supporting clique contains at most
\begin{equation}\label{eq:mark-cap}
 \kappa=2q+p
\end{equation}
marked vertices. Its own blocks contribute at most $2q$, and each
of the other blocks contributes at most one vertex.

These choices ensure that $M_i-S_i$ embeds in a disjoint union of
windmills. For $D_1$ at most $L$ vertices remain in the configuration.
For $D_2,D_3$ the deletion leaves at most two cliques meeting in one
vertex, together with possibly a separate clique. In $D_4$ the four
petals separate. In all other cases every edge between windmills and
every extra edge within one is removed. The two special blocks will
allow us to put an extra edge \emph{inside} a single petal when mapping
a set of deleted vertices.

\subsection{The single forbidden graph}
Take disjoint copies of the $M_i$. In addition take $p$ disjoint
windmills, marking in each a block of $q$ leaves in one petal. Write
$U$ for the union of these last $p$ blocks. Add an edge $ab$ between
vertices of two different blocks in $U$. Set $S=\bigcup_{i=1}^g S_i$.
Finally join every two distinct groups in
\[
                 U,\ S_1,\ldots,S_g
\]
completely. This completes the construction of $H$. Each group has size $k$,
and a vertex in a group has $s$ neighbours from the other groups.
Call the edges between groups \emph{join edges}. Supporting cliques
from different groups are disjoint.

We record the two ways we will use $s$ vertices in a host graph $G$.
For any $s$-set $P$, an embedding of $H$ in $G$ gives an embedding of
$H-T$ in $G-P$ for some $s$-set $T$, by enlarging the inverse image of
$P$. In the reverse direction it suffices that $P$ be complete to
$G-P$ and that $H[T]$ embed in $G[P]$. In particular if $P$ consists
of universal vertices only the embedding of $H-T$ is needed.

For $T=S$ the graph $H-T$ is $D_0$ together with graphs embeddable in
disjoint windmills. For each $i$ set
\begin{equation}\label{Ti}
           T_i=(S\setminus S_i)\cup U.
\end{equation}
Then $H-T_i$ consists of $D_i$ and graphs embeddable in disjoint
windmills. Also
\begin{equation}\label{replace}
                      H[T_i]\subseteq H[S].
\end{equation}
Fix the groups other than $S_i$ and send the two blocks containing
$a,b$ to the two special blocks of $S_i$. Their supporting petal
supplies $ab$. Send the remaining blocks bijectively to the remaining
blocks. In particular no edge between two extra windmills is needed
for any of these deletions.

\section{Saturated examples}\label{sec:upper}

\begin{lem}\label{upper}
For every sufficiently large $\F$-free cubic graph $B$ and every
$T\subseteq V(B)$, the graph $J(B,T)$ is $H$-saturated.
\end{lem}
\begin{proof}
Suppose, after deleting $s$ vertices of $H$, the remaining graph embeds
in $W(B,T)$. Each supporting clique retains at least $L-s$ vertices,
so maps into a unique petal. Distinct supporting cliques map to distinct
petals. Otherwise their images would use at least $2(L-s)-1>L$ vertices
in one petal, since the source cliques share at most one vertex.
Thus each target petal contains images of marked vertices from at most
two supporting blocks in the following sense. We assign a marked
vertex to the petal containing the image of its supporting clique.
A leaf sees only vertices of its own petal and each of those marked
neighbours is assigned to that petal, except that a marked centre can
also be assigned to any other petal at the same centre. A centre can
see vertices assigned to petals at its own centre and at the three
adjacent centres. Hence there are at most $12$ possible petals to
which marked neighbours of any vertex can be assigned. Each accounts
for at most $2q$ marked vertices, so every vertex has at most $24q$
surviving marked neighbours.

The number of surviving marked vertices is at least $(g+1)k-s=k$.
If there are at least two surviving groups, a vertex in the smallest
nonempty group sees at least half the surviving marked vertices.
But $k/2>24q$. Thus precisely one group survives, in its entirety,
and the deleted set is $S$ or one of the $T_i$. In either case,
$W(B,T)$ would contain one of the configurations forbidden by
Lemma~\ref{wind}.

To saturate a missing edge use $D_0$ for leaves of different windmills
and $D_5$ for leaves of distinct petals of one windmill. For a leaf and
a different centre use $D_6$ or $D_7$, taking all three neighbours of
the centre in $B$. For two centres use $D_8$, with one endpoint as the
centre of the star and the other as its fourth neighbour. Each time
the new edge supplies the indicated edge. Use $T=S$ or $T=T_i$ as
appropriate, placing the remaining fragments in fresh windmills.
At a centre with a third petal, choose the two petals in the witness
to contain any leaves prescribed there. The number of fresh windmills
required is bounded in terms of $H$. The universal clique completes the
embedding.
\end{proof}

\section{Locating a common set of neighbours}\label{sec:lower}

Let $G$ be $H$-saturated, of sufficiently large order $n$, with
\begin{equation}\label{budget}
                     2e(G)\le(\beta+\alpha+1/L)n .
\end{equation}
We will show that $G=J(B,T)$ for an $\F$-free cubic graph $B$ and a set of centres $T$.
Let $H_0$ be the graph from the same construction with three
petals in $D_4$. Every edge of $H$ lies in a copy of $H_0$. To
see this, discard the private vertices of an unmarked petal of $D_4$,
choosing it to avoid the prescribed edge. At least two such petals
are available. Therefore adding any missing edge of $G$ gives a
copy of $H_0$ containing that edge. The next lemmas use copies of
$H_0$ with this property to find a common neighbourhood and cover
all vertices outside it. Let
\[
 D_{\rm hi}=1000(\beta+1)^2,\quad Z=\{v:d_G(v)\ge D_{\rm hi}\},
 \quad R=V(G)\setminus Z.
\]
For $v\in R$ put $b_v=|N_G(v)\cap Z|$ and $c_v=d_G(v)+b_v$.
Since $\alpha+1/L=1/2+5/(2(2L-1))+1/L\le 0.501$,
\eqref{budget} bounds the degree sum by $(\beta+0.501)n$.
In particular $\beta|Z|\le n/1000$. We also have
\begin{equation}\label{edgecount}
                 2e(G)=2e(G[Z])+\sum_{v\in R}c_v .
\end{equation}
Call vertices of $R$ \emph{distant} if their distance in $G[R]$ exceeds
three, allowing infinite distance. For each vertex only $O(1)$ vertices
of $R$ are within distance three, since $G[R]$ has bounded maximum
degree.

\begin{lem}\label{distant}
For distant $v,w$ with $c_v,c_w\le\beta$, every embedding of $H_0$ in
$G+vw$ that uses $vw$ maps $ab$ to $vw$. Both vertices have score $\beta$, degree
$m_0+s$, and the same $s$ neighbours in $Z$. These neighbours contain
a copy of $H[S]$. The closed neighbourhood of either vertex in $G[R]$
is a petal of a windmill in $G$ whose vertices all avoid
the indicated $s$ neighbours.
\end{lem}
\begin{proof}
If $ij$ maps to $vw$, all common
neighbours of $i,j$ map to $Z$. Hence, with the weight from~\cite{CP},
\[
 \wt(ij)=\max(d_H(i),d_H(j))+|N_H(i)\cap N_H(j)|
          \le 1+\max(c_v,c_w).
\]
An edge in any of the prescribed cliques of size at least $L-t$ has
weight at least $2(L-t)-3>\beta+1$. For the extra edges of $D_1$
the bound is $L+t-1>\beta+1$. An edge incident with a windmill centre
has maximum endpoint degree at least $2m_0>\beta+1$.
For the extra edge of $D_5$ both ends are marked, with at least
$s+1$ common neighbours including their centre, and have degree at
least $m_0+s+1$.

For a join edge between groups $I,J$ let $i\in I$ and $j\in J$.
There are $s-k$ marked vertices outside these groups, all mapping
to $Z$. The sets $I\setminus\{i\}$ and $J\setminus\{j\}$ are completely
joined, so one maps entirely to $Z$. Otherwise a path of length three
in $G[R]$ joins $v,w$. If $J\setminus\{j\}$ maps to $Z$, then the
image of $i$ has at least
\[
              (s-k)+(k-1)+(q-1)=s+q-2
\]
neighbours in $Z$, since its own $q-1$ block mates are common neighbours
as well. Its degree in $G$ is at least $m_0+s-1$, a contradiction.
The other case interchanges $I,J$.

Only $ab$ remains. Its ends have degree $m_0+s+1$ and common
neighbourhood exactly $S$. Equality is forced at both ends. The image
of $S$ exhausts both neighbourhoods in $Z$, and the other $m_0$
neighbours of each endpoint are precisely the other vertices of its
petal. The associated second petals also avoid the image of $S$ by
injectivity.
\end{proof}

Call $v\in R$ \emph{tight} if $c_v=\beta$. Let $B_-=\{v\in R:c_v<\beta\}$.
No two vertices of $B_-$ can be distant, by Lemma~\ref{distant}, so
$|B_-|=O(1)$. Write $E=\sum_{v\in R}(c_v-\beta)_+$, where
$x_+=\max(x,0)$. Subtracting $\beta|R|$ from the score sum and
restoring the deficits at $B_-$ gives
\[
 E\le 0.501n+\beta|Z|+\beta|B_-|\le 0.503n
\]
for sufficiently large $n$. There are at most $E$ vertices with
$c_v>\beta$. Hence there are at least $0.495n$ tight vertices for
large $n$. Each has a distant tight partner, and any two tight
vertices have a third tight vertex distant from both. Thus all
tight vertices have the same neighbourhood $P$ in $Z$. In
particular $|P|=s$ and
\begin{equation}\label{core}
                         H[S]\subseteq G[P].
\end{equation}

\begin{lem}\label{many}
For at least $0.9n$ tight vertices $v$ we have
\begin{equation}\label{anchor}
 N_G(v)=P\cup(C_v\setminus\{v\}),\qquad C_v\subseteq R,
\end{equation}
where $C_v$ is an $L$-clique and has exactly one vertex $h_v$ of degree
at least $3m_0/2$ in $G$. In $G-P$ this clique is a petal of a windmill
centred at $h_v$.
\end{lem}
\begin{proof}
For each tight $v$, Lemma~\ref{distant} gives a windmill with petal
$C_v=N_{G[R]}[v]$ and a centre there of degree at least $2m_0$.
Put $Y_0=\{y\in R:d_G(y)\ge 3m_0/2\}$. Every $y\in Y_0$ has
$c_y-\beta\ge1000$ by the choice of $L$, so $|Y_0|\le n/1000$.

Let $a_0$ count tight vertices, $b_0$ count tight vertices with at
least two neighbours in $Y_0$, and $u$ count vertices outside $Y_0$
with score greater than $\beta$. The excess at each vertex counted
by $u$ is at least one. At each $y\in Y_0$, allocate
$(c_y-\beta)/d_G(y)$ units of excess to each incident edge.
This is at least $1/4$, and it is at least $0.499$ when
$d_G(y)\ge2m_0$. Charge one incidence at the chosen centre for
each tight vertex and one at a second neighbour in $Y_0$ for
each of the $b_0$ vertices. These incidences are distinct. Thus
\[
 u+0.499a_0+b_0/4\le E\le 0.503n .
\]
Since $a_0+u\ge n-|Z|-|B_-|-|Y_0|\ge0.997n$, this yields
$0.501u+b_0/4\le 0.006n$, and hence $a_0-b_0\ge0.9n$.
A tight vertex itself has degree $m_0+s<3m_0/2$, so for each
of these $a_0-b_0$ vertices the chosen centre is the only
vertex of its petal in $Y_0$.
\end{proof}

\section{Removing the exceptional vertices}\label{sec:remove}

Write $Q=G-P$. We use one local lemma first to cover all but a
bounded number of vertices and then to cover every vertex. In the following lemma
the degree of a vertex in $Q$ counts only its neighbours outside $P$.

\begin{samepage}
\begin{lem}\label{propagate}
Let $v,C=C_v,h=h_v$ be as in Lemma~\ref{many}, and take
$w\in V(Q)\setminus C$. Suppose either
\begin{enumerate}
\item $N_G(w)\cap C=\varnothing$, or
\item $|N_G(w)\cap C|\le101$ and $d_Q(h)\le 2L+100$.
\end{enumerate}
Then $w$ is adjacent to all of $P$ and is covered in $Q$.
\end{lem}
\end{samepage}
\begin{proof}
By \eqref{anchor}, $vw$ is missing. In a copy of $H_0$ in
$G+vw$ using $vw$, write
$i,j$ for the preimages of $v,w$. They are adjacent. The edge $vw$
has at most $s+101$ common neighbours, so $ij$ lies in none of the
prescribed cliques of size at least $L-t$ and is not an extra edge
of $D_1$, which has $t-1$ common neighbours. Also $i$ cannot be a
windmill centre since $d_{G+vw}(v)=L+s<2m_0$.

Suppose $i$ belongs to a supporting $L$-clique $K$ with $j\notin K$.
The image of $K$ lies in $C\cup P$ and uses at least $L-s$ vertices
of $C$. If a neighbour of $i$ other than $j$ lies in a supporting
clique disjoint from $K$, the image of this second clique is present
in $G$ and meets $C$ in at most $s$ vertices. If the neighbour maps
into $C\setminus\{h,v\}$, membership in both cliques forces degree
at least $2L-s-1>3m_0/2$ in $G$. Thus the neighbour maps into
$P\cup\{h\}$. A windmill centre in $K$ other than $i,j$ likewise
maps into $P\cup\{h\}$ by its degree.

For a join edge $ij$, the $s-1$ marked vertices other than $j$ in
groups different from the group of $i$ use these $s+1$ positions.
Also, of the $q-1$ other vertices in the block of $i$, at least
$q-1-101$ must map into $P$, since they are common neighbours
of $i,j$ and at most $101$ can map into $C$. The two sets of
vertices are disjoint, so $ij$ cannot be a join edge.

The remaining possibilities are $ab$, the extra edge of $D_5$,
or the edge $xz$ of $D_6$ or $D_7$. In the last two cases $i=x$.
In every case $i$ is a leaf of a specified windmill. Let $u$ be its
centre, $K$ its petal and $I$ its marked group. Let $M$ be the set
of the $s$ marked vertices in the other groups. Both $i$ and $j$
are adjacent to all of $M$. The images of $M$ together with the
image of $u$ fill $P\cup\{h\}$. The $L-1$ other vertices of $K$
therefore fill $C\setminus\{h\}$.

In the first case of the lemma all common neighbours of $v,w$ lie
in $P$, so $u$ maps to $h$. In the second case suppose $h$ is the
image of $y\in M$. Its supporting clique is disjoint from $K$,
and only vertices of $M$ in this clique can map into $P$, at most
$\kappa$ by \eqref{eq:mark-cap}. The vertex $y$ also sees all
marked vertices of $I$, including at least $k-\kappa$ outside $K$.
Their images avoid $C\cup P$, since that set is filled by the
images of $K\cup M$. Counting the neighbours of $h$ in $C$, in
the supporting clique of $y$ outside $P$, and among these last
vertices gives
\[
 d_Q(h)\ge (L-1)+(L-1-\kappa)+(k-\kappa)>2L+100.
\]
The three counts are disjoint, and the edges counted at $h$ all
belong to $G$. This contradicts the second hypothesis.

Thus $u$ maps to $h$ and $M$ maps onto $P$, so $w$ sees all of $P$.
For $ab$ and the extra edge of $D_5$, the windmill of $j$ makes
$w$ a leaf in $Q$. For $D_6,D_7$, the star of windmills at $j$
gives the other covering alternative. Each covering copy is in
the same piece as $j$ and uses only edges already present in $G$.
\end{proof}

We will use the following greedy observation twice. A family of $M$
nonempty sets, each of size at most $a$, with each point in at most
$b$ members, contains at least $M/(ab)$ pairwise disjoint members.
Selecting a member discards at most $ab$ members that meet it.

Each vertex of any $C_v$ has degree less than $D_{\rm hi}$ and
belongs to at most $D_{\rm hi}+1$ indexed cliques by \eqref{anchor}.
The observation gives $\Omega(n)$ disjoint $C_v$'s. Any vertex
of $Q$ that is uncovered or misses a neighbour in $P$ must meet
every such clique in its closed neighbourhood, by the first
case of Lemma~\ref{propagate}. It therefore has degree $\Omega(n)$.
There are only $O(1)$ such vertices by \eqref{budget}.

\subsection{A second edge count}
Set $N=v(Q)=n-s$ and
\[
 Y=\{y:d_Q(y)\ge 2m_0\},\qquad X=V(Q)\setminus Y.
\]
A covered vertex of $X$ is necessarily a leaf of a windmill and hence
has degree at least $m_0$ and at least one neighbour in $Y$. Define
\[
 E_X=\sum_{x\in X}(d_Q(x)-m_0)_+,\qquad
 E_Y=\sum_{y\in Y}(d_Q(y)-2m_0),
\]
Missing edges between $P$ and $Q$ and deficits below $m_0$ in $X$
contribute only $O(1)$. Summing degrees in $Q$ and counting the
incidences from $X$ to $Y$ gives
\begin{align}
 E_X+m_0|Y|+E_Y&\le(\alpha+1/L)N+O(1),\label{sum2}\\
 N-|Y|&\le 2m_0|Y|+E_Y+O(1).\label{inc2}
\end{align}
The incidence bound gives $m_0|Y|\ge
\frac{m_0}{2m_0+1}(N-E_Y)-O(1)$. Substituting this into
\eqref{sum2} and using $\alpha=(m_0+3)/(2m_0+1)$ yields
\begin{equation}\label{slack}
 E_X+\tfrac12 E_Y\le
 \left(\frac3{2L-1}+\frac1L\right)N+O(1)\le \frac{3N}{L}
\end{equation}
for sufficiently large $n$. Also \eqref{sum2} gives $|Y|\le N/L$,
since $\alpha+1/L<m_0/L$.

\begin{lem}\label{finalcover}
Every vertex of $Q$ is covered and adjacent to all of $P$.
\end{lem}
\begin{proof}
The centres $h_v$ of Lemma~\ref{many} belong to $Y$, and their
petals have all other vertices in $X$. Let $D$ be the set of these
distinct centres. Since each $v$ counted there is adjacent to its
centre in $Q$,
\[
                 0.9n\le\sum_{y\in D}d_Q(y)\le 2m_0|D|+E_Y .
\]
Hence $|D|\ge 0.4N/L$. Choose one corresponding pair $v,C_v$ for
each centre. At most $6N/(102L)$ of these centres have degree greater
than $2L+100$ in $Q$, by \eqref{slack}.

For each chosen clique call a noncentral vertex exceptional in that
clique if it has a neighbour outside the clique in $Q$. If $x$
is exceptional in a chosen clique, fix such a clique and put
$e_x=d_Q(x)-m_0\ge1$. Every other chosen clique through $x$ has
a distinct centre in $Y$ outside the fixed clique, which contains
just one vertex of $Y$. Thus $x$ occurs in at most $1+e_x$
chosen cliques. The number of exceptional occurrences is at most
$2E_X\le6N/L$, so at most $6N/(100L)$ cliques have at least
$100$ exceptional occurrences. At least $N/(4L)$ cliques
satisfy both the centre-degree and the
exceptional-vertex bounds.

Any fixed $w\in Q$ lies in at most $D_{\rm hi}+1$ of these cliques.
Choose one avoiding it. Its neighbours there can only be the centre
and the exceptional vertices. Case 2 of Lemma~\ref{propagate} applies.
\end{proof}

\subsection{Disjoint windmills and the end of the proof}
We still have to justify the availability of fresh windmills for each
of the deletions in \eqref{Ti}. In particular the windmills given by
coverage need not a priori be disjoint.

\begin{lem}\label{packing}
The graph $Q$ contains $\Omega(N)$ pairwise vertex-disjoint windmills.
\end{lem}
\begin{proof}
For $x\in X$ put $r_x=|N_Q(x)\cap Y|\ge1$, using
Lemma~\ref{finalcover}. The number of incidences at $Y$ in excess of
one per vertex of $X$ is
\[
 B_0=2e(Q[Y])+\sum_{x\in X}(r_x-1)
     =2m_0|Y|+E_Y-|X|.
\]
By \eqref{sum2} and $|Y|\le N/L$,
\[
 B_0\le (2\alpha+2/L-1)N+|Y|+O(1)\le 8N/L .
\]
Count at each $y\in Y$ its neighbours in $Y$ and its neighbours $x\in X$
with $r_x\ge2$. The sum of these counts is at most $2B_0$.

For each $y\in D$ from the preceding proof choose the windmill from
Lemma~\ref{many}. If one petal contains a second vertex in $Y$, every
one of its $L-1$ vertices other than $y$ is counted at $y$. This
disqualifies at most $2B_0/(L-1)$ centres. At least $N/(4L)$
windmills remain, each with all its leaves in $X$. A centre occurs
in just one of these windmills. A leaf belongs to fewer than $2L$
of them, since their distinct centres are its neighbours.
The greedy observation applied with $a=2L-1$ and $b=2L$
gives $\Omega(N)$ disjoint windmills.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{transfer}]
If $Q$ contained any $D_i$ with $i\ne0$, embed $H[T_i]$ in $P$ by
\eqref{replace} and \eqref{core}. Put $D_i$ on its given copy, and
embed the rest of $H-T_i$ in fresh disjoint windmills using
Lemma~\ref{packing}. A fixed copy of $D_i$ meets only a bounded number
of the disjoint windmills. All edges to $P$ are present by
Lemma~\ref{finalcover}, contradicting $H$-freeness. For $D_0$ use
$T=S$ in the same argument. Thus $Q$ avoids $\D$.
Lemma~\ref{wind} yields $Q=W(B,T)$ for an $\F$-free cubic graph $B$.
Completing $P$ to a clique produces $J(B,T)$, which is $H$-free by
Lemma~\ref{upper}. Saturation forces $G=J(B,T)$. The order and
edge count are precisely those in the proposition, as established
before. This proves part~(2), and Lemma~\ref{upper} gives part~(1).
\end{proof}

\section{Intervals of low and high saturation density}
\label{sec:intervals}

\begin{proof}[Proof of Theorem~\ref{main}]
Apply Proposition~\ref{transfer} to the family in Lemma~\ref{sparse}.
For every sufficiently large $n$, if an extremal graph lies below
the threshold $(c+\varepsilon)n$, its edge count is at least
$c(n-s)+\binom{s}{2}$ by \eqref{eq:join-count}. Otherwise the
threshold itself gives the lower bound $cn-O(1)$.

Write $X_h=s+Ab_h$ and $a=6A$. Since $A=2D+1$ and $12\mid L$,
we have $\gcd(a,D)=1$. For sufficiently large $h$ define
\[
 I_h=[X_h+D(a-1),\ X_h+a(2^h-2)]\cap\mathbb Z.
\]
Given $n\in I_h$, choose $0\le\ell<a$ with
$D\ell\equiv n-X_h\pmod a$. Then $j=(n-X_h-D\ell)/a$ is an
integer between $0$ and $2^h-2$. The order $b=b_h+6j$ is available
by Lemma~\ref{sparse}, and for sufficiently large $h$ we have
$\ell\le b$. Proposition~\ref{transfer} now gives an $H$-saturated
graph with $cn+O(1)$ edges, uniformly in $n\in I_h$, since $\ell<a$.
Combining with the lower bound proves $\sat(n,H)=cn+O(1)$ throughout
$I_h$.

All possible orders below the threshold at height $h$ lie between
$X_h$ and $Y_h=s+(A+D)(b_h+6(2^h-2))$. The estimates
\[
 \frac{A+D}{A}<\frac32,\qquad
 \frac{b_h+6(2^h-2)}{b_h}<\frac{13}{10}
\]
give $Y_h-s<(39/20)(X_h-s)$. On the other hand
$X_{h+1}=2X_h+O(1)$. Thus $Y_h<X_{h+1}$ for all sufficiently
large $h$, and all these ranges from successive heights are disjoint
and in increasing order. The finitely many earlier heights have
bounded order, so for sufficiently large $h$ the interval
\[
 J_h=(Y_h,X_{h+1})\cap\mathbb Z
\]
contains no possible order below the threshold. Thus
$\sat(n,H)>(c+\varepsilon)n$ throughout $J_h$.

The two interval lengths are each $\Omega(2^h)$ and their starting
points are $\Theta(2^h)$. This gives the claimed constant $\delta$.
Every infinite set with bounded gaps meets both sequences of intervals
at arbitrarily large orders, so the two density bounds yield the
conclusion about limits.
\end{proof}

\appendix
\section{Lean verification}
The graph construction and the quantitative statement of
Theorem~\ref{main} have been verified in Lean~4.19.0 with
Mathlib~4.19.0. The archive
\texttt{saturation\_all\_residues\_lean.zip}
contains the source, build instructions, and axiom audit.
The main declarations are
\begin{quote}
\nolinkurl{SaturationQuantitativeBands.quantitative_main_theorem}\par
\nolinkurl{SaturationEveryResidue.main_theorem}
\end{quote}
The first gives the density bounds and proportional interval lengths.
The second gives nonconvergence on every residue class of every
positive modulus.
Both are unconditional. They depend only on the standard Lean
axioms \texttt{propext}, \texttt{Classical.choice}, and
\texttt{Quot.sound}.

The development checks the cubic encoding with variable marker
sizes, the saturation and edge counts of the examples, and the
density argument. The paper also gives a full structural
classification below the density threshold. The Lean proof
obtains the order restriction and the edge lower bound from a
spanning graph formed by the petals and the cubic centre graph. If there are $b$
centres and $p$ petals, coverage gives $p\ge 2b$ and the density
bound gives $p\le 3b$ for large orders. This suffices for the
quantitative interval argument.
\end{document}